\documentclass[11pt,a4paper]{article}
\usepackage[margin=28mm,top=25mm,bottom=26mm,headheight=14pt,headsep=10mm]{geometry}
\usepackage{amsmath,amsthm,amssymb,graphicx,xcolor,fancyhdr}
\usepackage{microtype}
\definecolor{ink}{HTML}{17344A}
\definecolor{sea}{HTML}{006B70}
\usepackage[colorlinks,linkcolor=sea,citecolor=sea,urlcolor=sea,pdfauthor={Bo Zhou},pdftitle={Local control and repeated writes}]{hyperref}
\fancypagestyle{plain}{\fancyhf{}\fancyfoot[C]{\small\thepage}}
\newtheorem{theorem}{Theorem}

\newtheorem{proposition}[theorem]{Proposition}

\newcommand{\parthead}[1]{\par\vspace{8pt}\noindent{\large\bfseries\color{ink}#1}\par\nobreak\vspace{2pt}\noindent\ignorespaces}
\newcommand{\topic}[1]{\par\noindent{\large\bfseries\color{sea}#1}\par\nobreak\vspace{3pt}\noindent\ignorespaces}
\newcommand{\proofnote}[1]{\par\vfill\hrule\vspace{5pt}\noindent{\footnotesize\textbf{Verification.} #1\par}}
\begin{document}
\thispagestyle{plain}
\begin{center}
{\small\color{sea}RESEARCH NOTE\quad $\cdot$\quad 23 December 2026}\par\vspace{8pt}
{\LARGE\bfseries\color{ink}Local control and repeated writes\par}
\vspace{5pt}
{\normalsize Bo Zhou\par}
{\small Shanghai Jiao Tong University\par}
{\small ORCID: \href{https://orcid.org/0009-0002-2407-244X}{0009-0002-2407-244X}\par}
\end{center}
\medskip
\noindent Suppose a sample writes a displacement on an integer register. How many copies of the same displacement must accumulate on that register before local controls can undo it? In a six-bit example the minimum positive multiplier falls from $16$ to $4$ to $1$ for three controllers. The first translates, the second can also reverse sign, and the third uses shears with one extra register of unknown initial value that must be restored. The correction may use any finite number of gates.

\parthead{1.\quad Which functions can a finite word produce?}
Let $B$ be a set of branches with at least one read head. A local head sees a specified label of $b\in B$. Let $A$ be the additive group generated by integer functions of individual heads and $G$ the allowed Boolean tests of individual heads. A translation $T_f$ adds $f(b)$ to the input $h$. An orientation change $R_g$ multiplies $h$ by $1-2g(b)$. The correction must work for every initial $h$. We identify Boolean test values with $0$ and $1$ in the integers.

\begin{proposition}
The attainable pure translations are precisely the additive group generated by
\[
 2^j a\,g_1\cdots g_j,\qquad j\ge0,\quad a\in A,\quad g_i\in G.
\]
With a second integer register, allow unit shears $(x,y)\mapsto(x,y+g x)$, their inverses and the reverse direction. Allow translations on either register. The analogous group of translations in one register with the other restored has the same generators without $2^j$.
\end{proposition}
\begin{proof}
Follow the image of zero. Each translation adds an element of $A$. A flip subtracts twice the current value times $g$. In the two-register case each shear adds or subtracts one current value times $g$ to the other. Both generated groups are stable under these operations.

For the converse apply $T_f,R_g,T_{-f},R_g$ in that order. The result is $h+2fg$. On two registers apply $T_f^x,S_g,T_{-f}^x,S_g^{-1}$. The result is $(x,y+gf)$. Repeated use in alternating directions, with the starting register chosen for the desired final direction, gives each product. Negation and concatenation give every finite sum.
\end{proof}
If all local functions have finite image and all their level sets are allowed tests, each is a finite integer combination of tests. In that case the two groups reduce to $A+2A^2+4A^3+\cdots$ and $\mathbb Z[A]$, respectively, where powers denote additive spans of pointwise products. This reduction applies to finite $B$ with all local predicates available.

\newpage
\topic{2.\quad A boundary and a six-bit construction}
The finite-image condition matters. On $B=\mathbb Z^2$ give one head $x$ and the other $y$. A finite program uses finitely many tests. Partition each axis by its test outcomes and select one infinite class on each axis. On the resulting rectangle every linear action in the word is fixed. Each component of the image of zero has the form $u(x)+v(y)$. Its rectangular difference vanishes, whereas for $2xy$ the difference is $2(x-x')(y-y')$. Thus $2xy\in2A^2$ is unavailable to the flip controller. Likewise $xy\in\mathbb Z[A]$ is unavailable with the specified Boolean shears.

\parthead{The finite instance}
Let $B=\mathbb F_2^6$. All binary linear forms are registered. A head can use any two, including dependent ones, and can implement an arbitrary integer function or Boolean test of them. Let $F(b)=b_1b_2\cdots b_6$ with bit values regarded as integers.

\begin{theorem}
The least positive $k$ allowing a correction of $kF$ on the same register is $16$ for translations alone, $4$ for translations and flips, and $1$ for translations and two-register shears.
\end{theorem}
\begin{proof}
Sum over all $64$ branches. For any two linear forms every nonempty fiber has cardinality divisible by $16$, so $\sum a$ is divisible by $16$ for $a\in A$. A product of two local functions uses at most four forms and has sum divisible by $4$. In the flip expansion the terms with $j=1$ thus have sum divisible by $8$, and all $j\ge2$ terms already have factor $4$. Since $\sum F=1$ the first two divisibility bounds follow.

For bits $x,y,z$ with $\oplus$ denoting parity, one has
\[
 4xyz=x+y+z-(x\oplus y)-(y\oplus z)-(x\oplus z)+(x\oplus y\oplus z).
\]
Apply the identity to the first and last triples and multiply. Each expanded term uses at most two registered parities, giving $16F$. Alternatively group the bits into three pairs. Start with translation by the first pair product. Twice use the previous word and its inverse in the four-operation construction, controlled successively by the remaining pair products. Flips yield $4F$ and shears yield $F$ with the second register restored. Taking inverses gives the corrections.
\end{proof}
The static problem is related to integral incidence matrices of affine flats, studied by \href{https://arxiv.org/abs/math/0312506}{Chandler, Sin and Xiang}. The extra comparison here keeps the registered information fixed while varying how a head can act on the current register.

\proofnote{Lean proves the six-bit minima and the recursive flip closure. Expansion into products, general shear closure and the infinite rectangle argument are given here on paper.\par\noindent\textbf{AI use.} Bo Zhou initiated and directed the research and coordinated the exploration. OpenAI Astra agents materially contributed to mathematical formulation, derivations, examples, Lean formalization, literature study, verification and writing. No independent full human proof review or journal peer review is claimed.}
\medskip\par\par\noindent\textbf{Formalization and provenance.} The \href{https://github.com/nbhby/local-control-repeated-writes/tree/20f090c982e7ff3e4082715ccf7397bd480cafc6}{fixed Lean source snapshot} is publicly available, with its statement--proof mapping and verification instructions. The 2 selected Lean declarations are registered in \href{https://palomar-registry.org/entry.html?id=PALOMAR-2026-12-24-000122&version=1}{PALOMAR-2026-12-24-000122 (version 1)}. The source is licensed under Apache-2.0; this does not license the paper. The work was motivated by arithmetic and operational constraints in \href{https://github.com/openai/math/tree/main/preprints/Arithmetic-tensor-geometry-December-11-2026}{Arithmetic Tensor Geometry (11 December 2026)}.
\end{document}